\documentclass[11pt,letterpaper,oneside]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{newtxtext,newtxmath}
\usepackage{microtype,booktabs,enumitem}
\usepackage[dvipsnames]{xcolor}
\usepackage{xurl}
\usepackage[unicode,colorlinks=true,linkcolor=MidnightBlue,citecolor=TealBlue,
 urlcolor=MidnightBlue,bookmarksnumbered=true,
 pdfauthor={ZiBo Diao (Tsinghua University)},
 pdftitle={Gaussian Cuts for Finite Group Codes and a Sixteen-Party Separation}]{hyperref}
\usepackage{bookmark}
\newtheorem{theorem}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newcommand{\F}{\mathbb F}
\newcommand{\Inn}{\operatorname{Inn}}
\newcommand{\E}{\mathbb E}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\cG}{\mathcal G}
\newcommand{\cR}{\mathcal R}

\setlist{itemsep=3pt,topsep=5pt}
\newcommand{\maketitlepage}[2]{%
  \thispagestyle{empty}
  \pdfbookmark[1]{Title and abstract}{cover}
  \begin{center}
  \vspace*{0.36in}
  {\LARGE\bfseries #1\par}
  \vspace{1.1em}
  {\large ZiBo Diao\\[4pt]{\normalsize Tsinghua University}\par}
  \vspace{1.25em}
  {\large\bfseries Abstract\par}
  \end{center}
  \noindent #2\par
  \clearpage\pagenumbering{arabic}}
\begin{document}
\pagenumbering{roman}
\maketitlepage{Gaussian Cuts for Finite Group Codes\\[5pt] and a Sixteen-Party Separation}{
Which properties of a tensor can one read from its bipartite flattenings?
For the indicator tensor of a subgroup of a product of finite groups, we
derive a formula for its ordinary spectral price at every placement of the
parties in Euclidean space. The price is a Gaussian average of log flattening
ranks. The formula applies over any field and to every compatible ordinary
spectral system on the whole flat. The new step relative to the abelian argument is to recover
long wires layer by layer using reversible local differences. On nonabelian
layers we replace group multiplication by cyclic shifts of locally readable
labels.

We apply this formula to a subgroup code on sixteen parties built from a
group of order \(2^{11}\). Its price function lies outside the closed convex
cone generated by complex pure Pauli stabilizer states of arbitrary finite
local dimensions. Yet whenever two parties merge, one binary linear code
matches the entire remaining function. Eight codes suffice to cover all
strict coarsenings. The same witness gives a squared-overlap bound of
\(2^{-t/44}\) against stabilizer states for \(t\) copies, allowing independent
local isometric embeddings.}

\section{Introduction}\label{sec:intro}
Place the parties at points \(x_j\in\mathbb R^d\), draw a standard Gaussian
vector \(g\), and order the parties by their projections onto \(g\).
Sweep a threshold \(u\) along this line. Each interval between successive
projections has one associated bipartition. Multiply its length by the
logarithm of the rank across that cut, then add over intervals. When does
the expected sum determine the price of a tensor at this placement?

For example, put every party in \(S\) at the origin and all remaining
parties one unit away at the same point. There is just one nontrivial
interval. Its expected length is \(\sqrt{2/\pi}\), so multiplying by
\(\sqrt{2\pi}/2\) gives exactly the log rank across \(S\). Conversely, by
varying the two clusters one can recover all cut values from a single
function of the placement. This simple observation is what allows an
inequality on finitely many cuts to separate entire price functions.

\subsection{The formula}
Let \(J\) be a nonempty finite set, let \(C\leq\prod_{j\in J}G_j\) be a
subgroup of a product of finite groups, and write \(\pi_S\) for projection
onto the coordinates in \(S\). Over a field \(F\) put
\[
 T_C=\sum_{c\in C}\bigotimes_{j\in J}e_{c_j},
 \qquad
 r_C(S)=\frac{|\pi_S C|\,|\pi_{J\setminus S} C|}{|C|}.
\]
Indeed, across a cut the support splits into disjoint rectangular blocks
indexed by a common quotient. Each nonempty all-ones block has rank one
over every field. Thus the number of blocks is the flattening rank, even
when the characteristic divides \(|C|\).

\begin{theorem}[Gaussian cut formula]\label{thm:price}
For every field \(F\), every \(d\geq 1\), every ordinary spectral system
\(H\) on the whole of \(\mathbb R^d\), and every placement \(x\),
\[
 H(T_C;x)=\frac{\sqrt{2\pi}}{2}\,
 \mathbb E_{g\sim N(0,I_d)}\int_{\mathbb R}
 \log_2 r_C\bigl(\{j:g\cdot x_j>u\}\bigr)\,du.
\]
\end{theorem}
Compatibility means that the prices for different finite sets of locations
agree when unused locations are added. The Euclidean geometric inputs are
specified in Section~\ref{sec:operation} following \cite{geo,arith}. The quantifier
over the whole flat matters. The theorem makes no such assertion about an
isolated spectral point on a single finite set of locations.

\paragraph{Boundary of the theorem.}
The tuple of quotient maps with normal kernels gives a subgroup code. More
general coset observations can lose this structure. Section~10 of the supplementary proofs gives a
counterexample over each field in which even an abelian realization of
the classical entropy vector fails to rescue the formula for the original
support tensor.

\subsection{Where noncommutativity enters}
The abelian argument in Appendix A of \cite{arith} reduces the price calculation to a
geometric operation. Duplicate every coordinate of a codeword at \(x_j\)
and \(x_j+v\), keeping the same word in both sets of registers. Write the
resulting tensor as \(T_C^{\{0,v\}}(x)\). The crucial identity is
\[
 H(T_C^{\{0,v\}}(x))=H(T_C;x)+\|v\|\log_2|C|.
\]
The difficulty is the lower bound. Linking many translated copies along
the segment direction should recover a wire carrying a full codeword over
a long distance. Ordinary group differences are local, but the translations
of a nonabelian group need not admit the simultaneous triangularization
used to extract that wire.

\paragraph{What a coordinate can read.}
Section~\ref{sec:local} constructs a normal series compatible with all coordinate
projections. At each step one must know which coordinates see a layer and
which see only the quotient. The new difference map acts separately at each
coordinate,
\[
 (a_j,b_j)\longmapsto (a_j,D_j(b_j,a_j)).
\]
For a fixed first argument \(a_j\), the replacement of \(b_j\) is a
permutation of its effective alphabet. On a nonabelian layer, the visible
coordinates use a common cyclic numbering that each can recover locally.
The cyclic shifts serve as the translations for the extraction. An
invisible coordinate must see the identity lift. On an abelian layer,
local sections correct the character error that a global choice of section
would otherwise leave. This separates the need for local invertibility from
the choice of a convenient action on each fiber.

\paragraph{Accounting for a long chain.}
Section~\ref{sec:operation} recovers the layers by restriction, degeneration and copying of
readable labels. The additional price in this comparison is bounded
independently of the chain length. Dividing by the number of links and
passing to the limit gives the claimed per-link contribution. This argument
compares prices and does not require a finite chain to split exactly under
invertible maps over the original field.

\paragraph{From segments back to cuts.}
Sections 8--9 of the supplement give the reduction following \cite{arith}.
Iterating the segment identity gives extrusion by a zonotope. Successive
projection sizes then determine the contribution in a generic projection
order. Pairing opposite directions combines the contributions of \(S\)
and its complement into
\[
 \log_2|\pi_S C|+\log_2|\pi_{J\setminus S} C|-\log_2|C|.
\]
For a full direct product this vanishes on every cut. For a diagonal
subgroup, every nontrivial cut contributes \(\log_2|C|\), recovering the
mean-width formula for a shared label.

\subsection{A separation that disappears under every merger}
A pure complex Pauli stabilizer state \(\psi\) has an abelian group of
labels \(P\). For the finite abelian alphabets of the Pauli model, Lemma~\ref{lem:stab}
gives \(2H(\psi;x)=H(T_P;x)\). Its price function is therefore the Gaussian
transform of its cut entropies. Two-cluster placements recover these
entropies. The finite collection of such evaluations is continuous for
pointwise convergence, so a strict linear separation there survives taking
the closed cone of functions.

\begin{theorem}[Separation]\label{thm:sep}
For sixteen labelled parties and any \(d\geq 1\), the price function of the
code constructed in Section~\ref{sec:witness} lies outside the closed convex cone generated by all these
stabilizer price functions, even as local dimensions vary. The witness uses
a group of order \(2048\). For its normalized complex state \(\Psi_*\),
every integer \(t\geq1\), and every normalized pure Pauli stabilizer state
\(\phi\) on the sixteen parties, we have
\[
 \left|\left\langle
 (\bigotimes_i V_i)\Psi_*^{\otimes t},(\bigotimes_i U_i)\phi
 \right\rangle\right|^2\leq 2^{-t/44}.
\]
The maps \(V_i,U_i\) are isometries into a common space at party \(i\).
\end{theorem}

A single \(V_i\) may act jointly on its \(t\) local copies. This statement
does not cover filtering or postselection.

\paragraph{Relation to earlier work.}
Khazaei's classical group-entropy separation \cite{kh} supplies the underlying
abelian inequality. Adding a full observer gives a seventeen-party
consequence by balancing. The sixteen-party construction uses a smaller
group, a balancing argument on the positive support, and a directed
deficit inequality. The cut vectors in our argument remove modular terms from abelian
rank functions. The role of balancing here is related to the description
of stabilizer entropy inequalities in \cite{sc}. We need a local version
in which the correction involves only a prescribed neighborhood.

\begin{theorem}[Matching under coarsening]\label{thm:cover}
For any fixed partition merging at least one pair of parties, there is a
binary linear code whose pure CSS state matches the price at \emph{every}
placement consistent with that partition. Among eighteen candidate codes,
eight can be selected in advance to cover all strict coarsenings.
\end{theorem}
Each
candidate changes the projection data at just one exceptional triple.
A merger that splits the triple across a block makes that triple unavailable
as a union of blocks. Testing all \(120\) pairs therefore suffices to
cover all coarsenings. The choice of code can depend on the merger.
Matching prices does not imply equivalence under local unitaries.
\section{Local differences for subgroup codes}\label{sec:local}

Throughout, logarithms have base two. We first discard unused letters,
so each projection onto the alphabet \(A_j=\pi_jC\) is surjective. We seek
a map \(D(b,a)\) on two codewords that can be computed one letter at a
time. For a fixed value of either argument the map in the other argument
should be a permutation. We also want the difference to induce translations
on the successive fibers of a quotient series. The last requirement is
where the ordinary difference \(ba^{-1}\) needs modification.

\begin{lemma}\label{lem:series}
There is a series \(1=N_0<\cdots<N_t=C\) of normal subgroups of \(C\)
such that the natural map
\[
 Q_i=C/N_i \longrightarrow \prod_j A_{ij},\qquad
 A_{ij}=A_j/\pi_jN_i
\]
is injective for each \(i\). Each layer \(K_i=N_{i+1}/N_i\) is abelian
or is perfect and centerless. In the second case each projection of
\(Q_i\) restricts on \(K_i\) to an injection or to the trivial map.
\end{lemma}
\begin{proof}
Suppose \(Q=Q_i\ne1\) is already embedded, with projections \(p_j\).
Choose a minimal nontrivial normal subgroup \(M\) of \(Q\). Since
\(M\cap\ker p_j\) is normal, \(p_j\) either sees \(M\) injectively or
kills it. Take the next layer to be
\[
 K=Q\cap\prod_jp_j(M).
\]
It contains \(M\), has the same coordinate images as \(M\), and is the
kernel of the simultaneous map to the next coordinate quotients. When
\(M\) is abelian so is \(K\).

Otherwise minimality applied to the characteristic subgroups \([M,M]\)
and \(Z(M)\) gives \([M,M]=M\) and \(Z(M)=1\). For \(q\in K\), each
injective coordinate supplies a unique \(m_j\in M\) with
\(p_j(q)=p_j(m_j)\). Conjugating \(M\) by \(q\) and projecting onto that
coordinate shows that the resulting automorphism is \(\Inn(m_j)\).
The trivial center forces all the \(m_j\)'s to agree. The other
coordinates vanish on both elements. Injectivity on \(Q\) now gives
\(q=m_j\), hence \(K=M\). Each step strictly decreases \(|Q|\).
\end{proof}

The intersection in this argument matters even for a binary code. In
\(C_2^2\), quotienting by the diagonal subgroup kills both coordinate
quotients while leaving a nontrivial global quotient.

\begin{lemma}\label{lem:read}
For a nonabelian layer \(M=K_i\), there is a numbering
\(\ell:Q_i\to\Z/|M|\Z\) bijective on every fiber of \(Q_i\to Q_{i+1}\)
and readable from any coordinate that sees \(M\). Each element of \(M\)
has a lift in \(N_{i+1}\) equal to the identity at every coordinate that
kills \(M\).
\end{lemma}
\begin{proof}
Each seeing coordinate determines conjugation \(\alpha(q)\) on \(M\).
Choose representatives \(\beta\) modulo \(\Inn(M)\) in the image of
\(\alpha\). Write
\(\alpha(q)=\beta\Inn(k(q))\). Then \(k(q)\) is unique and
\(k(qm)=k(q)m\). An arbitrary set bijection
\(\tau:M\to\Z/|M|\Z\) yields \(\ell=\tau k\). It need not respect the
group law.

For a coordinate \(j\) killing the layer,
\(\pi_j N_{i+1}=\pi_j N_i\). Hence
\(B_j=N_{i+1}\cap\ker\pi_j\) maps onto \(M\), by correcting any lift
with an element of \(N_i\). If two normal subgroups of \(N_{i+1}\) map
onto \(M\), so does their commutator subgroup by perfectness. It is
contained in their intersection. Induction gives surjectivity for the
intersection of all the \(B_j\)'s. Choose a section \(\sigma_i\) there.
\end{proof}

\begin{proposition}\label{prop:diff}
There is a coordinatewise difference \(d=D(b,a)\) compatible with all
the \(Q_i\). Fixing either input gives a permutation on the code, on each
coordinate alphabet and on each quotient. On a nonabelian layer,
\(\ell_i(b)=\ell_i(a)+\ell_i(d)\), with the arguments projected to \(Q_i\).
On an abelian layer the recurrence in \(Q_i\) is \(b=dh_i^{-1}a\), where
\(h_i\) depends only on the two inputs in \(Q_{i+1}\) and is computable
coordinatewise there.
\end{proposition}
\begin{proof}
Start with \(p=ba^{-1}\), writing \(p^{[i]}\) for its image in \(Q_i\).
Visit layers in order \(t-1,\ldots,0\). Leave an abelian layer unchanged.
For every other layer, set
\[
 p\gets p\,\sigma_i\!\left(k_i(p^{[i]})^{-1}
 \tau_i^{-1}\bigl(\ell_i(b^{[i]})-\ell_i(a^{[i]})\bigr)\right).
\]
Lemma~\ref{lem:read} makes each update local. It fixes every previously
processed quotient and sets the required number on this fiber. Take
\(d\) to be the final \(p\). In an abelian layer \(h_i\) is the ordered
product of the earlier corrections projected to \(Q_i\). Thus the
recurrence follows from \(d=ba^{-1}h_i\) there. Given either input and
the output, recover the missing input one layer at a time using the
numbering or the recurrence. This proves bijectivity on every quotient.
For a single coordinate, fix a lift of the known input and vary the other
word. Surjectivity of the corresponding output letter implies bijectivity
on its finite alphabet.
\end{proof}

\section{Recovering a long wire}\label{sec:operation}

An ordinary system assigns a price to every nonzero tensor on every
finite set of locations in the flat. On a fixed set of at least two
distinct locations the price is a positive multiple of the logarithm of
an ordinary spectral point. This point is monotone under local linear
restriction, multiplicative under tensor product and additive under
direct sum. Prices are consistent under adding unused locations, with
coincident registers grouped into one local space. A binary wire has
price equal to the distance between its ends. A tensor at one location
has price zero.

We use the ordinary spectral geometry of \cite{geo,arith}. In particular,
the price of a common \(m\)-valued label on \(P\) equals \(W(P)\log m\),
where \(W(P)=\sqrt{2\pi}\,\E\max_{p\in P}g\cdot p\).
Extending an already readable label to more readers costs at most the
increment in \(W\) times \(\log m\). We use joint convexity in the
locations, translation invariance and comparison under scalar extension
and degeneration. The precise hypotheses and the fixed-location
algebraic arguments appear in Sections 1 and 3 of the supplement.
In particular, all comparisons after scalar extension take place on a
common finite set of locations.

\begin{lemma}[Extrusion]\label{lem:extrude}
Write \(T_C^P(x)\) for the sum over one word \(c\) with letter \(c_j\)
copied at each \(x_j+p\), \(p\in P\). For any \(v\in\R^d\),
\[
 E:=H(T_C^{\{0,v\}}(x))=H(T_C;x)+\|v\|\log|C|.
\]
\end{lemma}
\begin{proof}
The upper bound follows from convexity by separating the base placement
from the displacement. At the base placement duplicate letters can be
copied locally. For displacement alone the two ends each hold a full
word. Formally apply convexity with weights \(1-1/q,1/q\), scaling the
base by \(1/(1-1/q)\) and the displacement by \(q\), then let \(q\)
increase. The latter wire contributes exactly \(\|v\|\log |C|\).

For the reverse bound, chain \(n\) translated copies along \(v\). At the
two ends collect complete words at \(0,nv\) at a total cost \(B_x\)
independent of \(n\). At interior location \(x_j+rv\) the adjacent words
\(c_{r-1},c_r\) meet in coordinate \(j\). Compute the letter of
\(d_r=D(c_r,c_{r-1})\) and keep also the neighboring quotient letters
needed below. For \(i<t\), put \(q_0\in Q_i\) and determine the trajectory by
\(D^{[i]}(q_r,q_{r-1})=d_r^{[i]}\). Write \(y_r\) for the image of \(q_r\)
in \(Q_{i+1}\). The tensor at the beginning of layer \(i\) is
\[
 U_i=\sum_{\mathbf d,q_0}e_{q_0}^{(0)}\otimes e_{q_{n-1}}^{(nv)}
 \otimes\bigotimes_{r=1}^{n-1}\bigotimes_j
 e_{((d_r)_j,(y_{r-1})_j,(y_r)_j)}^{(x_j+rv)}.
\]
Here \(\mathbf d\in C^{n-1}\) is unrestricted. At layer zero the change
of variables is bijective by Proposition~\ref{prop:diff}, so \(H(U_0)\le nE+B_x\).
We show that one can extract a wire of size \(|K_i|\) and leave \(U_{i+1}\).

Fix \(\mathbf d,y_0\). The upper trajectory is determined. In a nonabelian
layer, the fiber transfer is a cyclic shift by the label of \(d_r^{[i]}\).
In an abelian layer choose a section \(s:Q_{i+1}\to Q_i\) and write
\(q_r=s(y_r)k_r\). Then \(k_r=\rho_r k_{r-1}\), with
\[
 \rho_r=s(y_r)^{-1}d_r^{[i]}h_{i,r}^{-1}s(y_{r-1})\in K_i.
\]
In both cases all transfer matrices are translations in a fixed abelian
group. Over an algebraic closure they admit a common triangular basis.
Conjugate on the two end registers using dual changes of basis and
degenerate to the diagonal by opposite powers of a parameter. Each
diagonal index \(\lambda\) survives once, with weight equal to the
product of its translation characters. This uses triangularity only,
so repeated characters in positive characteristic cause no loss.

Copy \(\lambda\) temporarily from the ends to the interior sites. The
increase of width over the segment is at most \(W(\{x_j\})\) if the
origin is chosen at a base point, by containment in the Minkowski sum
of the segment and the convex hull of the base. In a cyclic layer a
seeing coordinate can cancel the character at each step. In the abelian
case factor the character as \(\chi_\lambda(k)=\prod_j\chi_j(p_j(k))\)
by extending it to the product of the projected abelian subgroups.
One can extend one generator at a time by taking a root in the algebraic
closure. No division by a group order is needed.

Choose local sections \(s_j\) and put \(u_j(y)=s_j(y_j)^{-1}p_j(s(y))\).
The interior site can compute
\[
 s_j((y_r)_j)^{-1}p_j(d_r^{[i]}h_{i,r}^{-1})s_j((y_{r-1})_j)
 =u_j(y_r)p_j(\rho_r)u_j(y_{r-1})^{-1}.
\]
Applying the inverse local characters cancels the transfer product up to
the ratio of \(\prod_j\chi_j(u_j(y))\) at the two ends. The ends have the
full quotient labels and cancel that ratio. Thus no interior register
needs a global section. Project the temporary quotient letters one level
further and remove the temporary index copies. Each surviving term has a
unique trajectory for its initial quotient and differences, so all
coefficients remain one. The result is the claimed wire times \(U_{i+1}\).

Finally \(U_t\) consists of \(n-1\) independent difference words. Writing
\(m=|C|=\prod_i|K_i|\), we obtain
\[
 n\|v\|\log m+(n-1)H(T_C;x)
 \le nE+B_x+W(\{x_j\})\log m .
\]
Divide by \(n\) and pass to the limit.
\end{proof}

\subsection{From extrusion to the Gaussian integral}

\begin{proof}[Proof of Theorem~\ref{thm:price}]
Let \(f(S)=\log|\pi_SC|\). Order coordinates by decreasing
\(u_j=g\cdot x_j\), with ties broken consistently, and let \(a_j\) be
the increment of \(f\) when \(j\) joins the prefix. For a fixed order,
coordinate \(j\) can supply a digit of length \(a_j\) bits. Indeed, the
letters compatible with any preceding prefix form a coset of the image
in coordinate \(j\) of the kernel on that prefix. Number each coset by
the same alphabet. The digit is locally readable, while knowledge of
the prefix determines the coset and hence decodes the letter.

For clarity, we give the two copying comparisons underlying the
projection-order argument of \cite{arith}. Form a centrally symmetric
zonotope \(Z\) as a sum of segments with directions \(x_j-x_k\) for
distinct locations, together with coordinate directions. Scale it so
\(h_Z(g)>\max_j|u_j|\) for \(g\ne0\), where \(h\) is the support function.
Its vertices \(V\) index chambers \(\Gamma_v\) of fixed order. Iterating
Lemma~\ref{lem:extrude} gives
\(H(T_C^{tV}(x))=H(T_C;x)+tW(Z)f(J)\).
Nonvertex sums can be added or removed at zero width cost by copying
a letter from the corresponding vertex readers.

For a label already readable on \(p+tV\), the width increment from adding
\((t+1)v+R\) tends to
\[
 \sqrt{2\pi}\,\E\big[{\bf1}_{\Gamma_v}(g)
 (h_Z(g)-g\cdot p+h_R(g))_+\big].
\]
This follows by subtracting the support functions inside the positive
part. Off the chamber the negative linear term in \(t\) dominates,
and an integrable multiple of \(\|g\|\) bounds the increment.

First collect the digits at \((t+1)v\) from the readers \(x_j+tV\), using
the order for that vertex. These digits recover the full word. The
limiting cost beyond \(tW(Z)f(J)\) is at most
\(H(T_C;x)+W(Z)f(J)-\sqrt{2\pi}\E\sum_j a_j u_j\), whereas the resulting
shared word requires \(W(Z)f(J)\) beyond the same baseline.
Conversely, start with the full word on \(tV\) and send digit \(j\) to
\((t+1)v+R_{v,j}\), where \(R_{v,j}\) consists of its own and all later
locations. Every output now has the prefix needed to decode its letter.
On the chamber, \(h_{R_{v,j}}(g)=u_j\). The reverse comparison proves
\(H(T_C;x)=\sqrt{2\pi}\E\sum_j a_j u_j\).

Finally \(\sum_j a_j u_j=f(J)\min u_j+\int_{\min u_j}^{\max u_j}f(S_z)\,dz\),
where \(S_z=\{j:u_j>z\}\). Adding the identity for \(-g\) gives the integral
of \(f(S_z)+f(S_z^c)-f(J)=\log r_C(S_z)\). Gaussian symmetry supplies
the factor \(1/2\). The integrand is bounded by \(\log |C|\) on an interval
of length at most \(\|g\|\operatorname{diam}\{x_j\}\) and vanishes elsewhere.
\end{proof}
\section{Stabilizers and a balanced inequality}\label{sec:balance}

For a symmetric set function \(s\) vanishing on the empty set, write
\(\cG_d(s)\) for the right side of Theorem~\ref{thm:price} with
\(s\) in place of \(\log r_C\). This is a continuous linear map into
the space of functions with pointwise convergence. Evaluating on unit
two-cluster placements gives a continuous left inverse.

\subsection{From Pauli labels to cuts}

Let \(A=\prod_i A_i\) with the \(A_i\) finite abelian. On \(\mathbb C^A\)
the Pauli operators translate by \(u\in A\) and multiply by a character
\(\chi\in\widehat A\), up to scalar phase. A pure stabilizer state is the
unique normalized common fixed vector up to phase of a commuting Pauli
subgroup with no nonidentity scalars. Let \(P\le A\times\widehat A\) be
the labels after erasing scalar phases. Write \(P_S\) for labels supported
inside \(S\). Averaging the subgroup gives the rank-one projector.
Taking its trace gives \(|P|=|A|\), since only the identity has nonzero
trace. Partial trace leaves precisely the subgroup supported on \(S\).
Thus the nonzero Schmidt coefficients are equal and the log rank is
\[
 s_\psi(S)=\sum_{i\in S}\log|A_i|-\log|P_S|.
\]

\begin{lemma}\label{lem:stab}
For every placement, \(2H(\psi;x)=H(T_P;x)\), and consequently
\(H(\psi;x)=\cG_d(s_\psi)(x)\).
\end{lemma}
\begin{proof}
Let \(D\) be the translation image of \(P\). Its purely diagonal labels
belong to the annihilator \(D^\perp\) by commutation, and equality follows
by counting. The diagonal equations fix one coset of \(D\) as support.
Translate it to \(D\). The translation equations then give equal moduli
and a phase \(q\), normalized by \(q(0)=1\), with
\[
 q(u+v)=q(u)q(v)B(u,v),\qquad
 B(u,v)=\chi_u(v)\quad ((u,\chi_u)\in P).
\]
The choice of lift is immaterial, and \(B\) is a symmetric bicharacter.
Let \(\Theta,\Omega\) be the uniform states on \(D^2\) with phases
\(B(u,v)\) and \(B(u,v)q(v)\), respectively. A coordinatewise Fourier
transform in the second register of \(\Theta\) selects precisely the
characters extending \(B(u,\cdot)\). Thus \(\Theta\) has the price of \(T_P\).

Take \(m\ge2\) divisible by the exponent of \(A\). For some \(k\) there
are bases modulo \(m\) in dimensions \(2k\) and \(4k\) whose dot product
has hyperbolic blocks \(\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)\)
except for a single last block
\(\left(\begin{smallmatrix}0&1\\1&1\end{smallmatrix}\right)\).
Indeed start with \(T_1=(1)\) and form
\(T_{a+1}=\left(\begin{smallmatrix}T_a&I\\-I&T_a^{\mathsf T}\end{smallmatrix}\right)\).
Then \(T_a^{\mathsf T}T_a=aI\). Use \(T=T_{m-1}\) or \(T_{m-1}\oplus T_{m-1}\);
the columns of \(E=\left(\begin{smallmatrix}I\\T\end{smallmatrix}\right)\)
and \(F=\left(\begin{smallmatrix}I\\0\end{smallmatrix}\right)\) have Gram blocks \(0,I,I\).
Change the \(F\)-basis to the differences \(e_j-e_{\rm last}\) and
\(e_{\rm last}\), with the contragredient change on \(E\). The new
\(F\)-Gram matrix \(M\) has diagonal \(2,\ldots,2,1\).
Subtract \(EL\) from \(F\) for an upper triangular integral \(L\)
satisfying \(L+L^{\mathsf T}=M-\operatorname{diag}(0,\ldots,0,1)\).

Apply these changes to the copy indices at every party. The polarizations
of the resulting phases match those of \(\Theta^{\otimes(k-1)}\otimes\Omega\)
and \(\Theta^{\otimes(2k-1)}\otimes\Omega\), respectively, by the Gram
matrices. The residual ratios are characters, extend to the product
alphabet and can be removed by local phases. Subtracting the resulting
price equalities eliminates \(H(\Omega)\) and yields \(2H(\psi)=H(\Theta)\).
Finally \(|\pi_SP|=|P|/|P_{S^c}|\) gives
\(\log r_P(S)=2s_\psi(S)\), proving the second assertion.
\end{proof}

\subsection{A directed inequality}

Use the sixteen labels \(x_1,\ldots,x_4,y_1,\ldots,y_4,a,q_{12},q_{34},
q_{13},q_{24},q_{23},c,d\). Juxtaposition denotes union. Write
\(H_s(V\mid P)=s(VP)-s(P)\) and
\(I_s(P;Q\mid V)=s(PV)+s(QV)-s(V)-s(PQV)\). Use the seven rows
\[
\begin{array}{c|cc}
 V&P_V&Q_V\\\hline
 q_{ij}\ (ij=12,34,13,24,23)&x_i y_j&y_i x_j\\
 c&q_{12}q_{34}&q_{13}q_{24}\\
 d&c q_{23}&x_4 y_1
\end{array}
\]
and define
\begin{equation}\label{eq:direct}
 L(s)=\sum_V I_s(P_V;Q_V\mid V)+\sum_{j=2}^4 H_s(a\mid x_jy_j)
       +H_s(x_1\mid y_1a)-H_s(x_1\mid dy_4).
\end{equation}
This retains the subgroup containment behind Khazaei's inequality
\cite{kh} and tracks each replacement in one direction.

\begin{lemma}\label{lem:direct}
If \(f\) is the projection entropy of an abelian subgroup code, then
\(L(f)\ge0\).
\end{lemma}
\begin{proof}
Write \(K_S\) for the intersection of observation kernels, \(X_i=K_{x_i}\)
and \(Y_i=K_{y_i}\). For subgroups put
\(\eta(U,V)=\log|U:U\cap V|\). This is the log size of the image of
\(U\) modulo \(V\). Passing through \(U\cap V\cap W\) gives the triangle
inequality. Intersecting both arguments with a fixed subgroup, or adding
the same subgroup to both, cannot increase \(\eta\), by the induced
injection or quotient map. The image of a sum also gives subadditivity
in the first argument. Direct counting yields
\[
 H_f(V\mid P)=\eta(K_P,K_V),\quad
 I_f(P;Q\mid V)=
 \log\frac{|K_V|}{|(K_P\cap K_V)+(K_Q\cap K_V)|}
 \ge\eta(K_V,K_P+K_Q).
\]

Replace each auxiliary kernel in the seven rows by the sum of its two
child intersections, recursively starting at the \(q\)'s. Call the result
at \(d\) the subgroup \(D^0\). With \(J_0=\sum_{j=2}^4(X_j\cap Y_j)\),
the required exact containment is
\[
 D^0\cap Y_4\ \le\ X_1+(Y_1\cap J_0).
\]
Indeed, expand \(z\in D^0\cap Y_4\) using \(w_{ij}\in X_i\cap Y_j\) with
\[
 b=w_{12}+w_{21}=w_{34}+w_{43},\qquad
 b'=w_{13}+w_{31}=w_{24}+w_{42},\qquad
 b+b'=w_{23}+w_{32},\quad z=b+b'+w_{41}.
\]
Then
\[
\begin{aligned}
 p_2&=w_{21}+w_{24}-w_{23}=w_{32}-w_{12}-w_{42},\\
 p_3&=w_{31}+w_{34}-w_{32}=w_{23}-w_{13}-w_{43},\\
 p_4&=w_{41}+w_{42}+w_{43}=z-w_{34}-w_{24}.
\end{aligned}
\]
Each \(p_j\) lies in \(X_j\cap Y_j\), with sum \(w_{21}+w_{31}+w_{41}\in
Y_1\). Adding \(w_{12}+w_{13}\) to that sum gives \(z\).

The triangle and contraction bounds applied down the expression tree
give \(\eta(K_d,D^0)\le\sum_V I_f(P_V;Q_V\mid V)\), since each of the
seven nodes occurs once. Use the containment, then replace \(J_0\)
by \(K_a\), to obtain
\[
 \eta(K_d\cap Y_4,X_1)\le\eta(K_d,D^0)+
 \sum_{j=2}^4\eta(X_j\cap Y_j,K_a)+\eta(Y_1\cap K_a,X_1).
\]
This is the desired inequality.
\end{proof}

\begin{lemma}\label{lem:balanced}
Let \(B_0=\{x_1,\ldots,x_4,y_1,\ldots,y_4\}\). On all pure stabilizer
cut vectors,
\[
 \mathcal B(s)=L(s)-3\bigl(s(B_0a)-s(B_0)\bigr)\ge0,\qquad
 \|\mathcal B\|_1\le44.
\]
\end{lemma}
\begin{proof}
Write \(s(S)=\sum_{i\in S}b_i-\log|P_S|\) as above. Write
\(L(s)=\sum_S\alpha_S s(S)\). The sum of coefficients containing a given
label vanishes except at \(a\), where it equals three. Put
\(K=\sum_{\alpha_S>0}P_S\), \(V_i=\pi_iK\), \(v_i=\log|V_i|\).
The annihilator of \(K\) in \(\prod_i\widehat V_i\) has projection entropy
\(g(S)=\sum_{i\in S}v_i-\log|K_S|\), by double annihilation on \(S\).
Hence \(g(S)\ge s(S)+\sum_{i\in S}(v_i-b_i)\), with equality on the
positive support. By Lemma~\ref{lem:direct},
\(0\le L(g)\le L(s)+3(v_a-b_a)\). Every positive term containing \(a\)
is supported inside \(B_0a\). Thus
\(v_a\le\log|P_{B_0a}|-\log|P_{B_0}|=b_a-H_s(a\mid B_0)\).
The norm bound follows by counting \(7\cdot4+5\cdot2+2\cdot3\) terms
with multiplicity.
\end{proof}

\section{A witness of order 2048}\label{sec:witness}

Use \(V=\F_2^6\), \(Z=\F_2^5\), writing binary vectors as integers with
coordinate one in the least significant bit. On \(V\times Z\) put
\[
 (u,z)(v,w)=(u+v,z+w+\beta(u,v)),\qquad
 \beta(u,v)=u_4v_4s+\sum_{i<j}u_jv_i c_{ij},
\]
where \(s=2\) as a vector mask and the \(c_{ij}\) in lexicographic order
are \(8,18,18,0,7,30,22,8,6,18,12,5,4,2,1\).
Bilinearity gives associativity. The commutator of the first two
coordinate generators has mask \(8\). For each row of Table~\ref{tab:group},
let \(U_i\) be the span of the indicated basis and put
\[
 N_i=\{(v,z):v\in U_i,\ \lambda_i\cdot z=\rho_i(v)\},
 \qquad \rho_i(v)={\bf1}_{\{i=x_1,\ v\in\{42,58\}\}}.
\]
\begin{table}[ht]
\centering
\caption{The sixteen quotient kernels. Each entry is a binary mask.}\label{tab:group}
\begin{tabular}{crl@{\hspace{4em}}crl}\toprule
\(i\)&\(\lambda_i\)&Basis of \(U_i\)&\(i\)&\(\lambda_i\)&Basis of \(U_i\)\\\midrule
\(x_1\)&2&36,16,14&\(a\)&4&19,13\\
\(x_2\)&22&48,18,1&\(q_{12}\)&16&48,16\\
\(x_3\)&1&8,7,2&\(q_{34}\)&8&40,8\\
\(x_4\)&13&40,4&\(q_{13}\)&7&36,2\\
\(y_1\)&6&48,28,2&\(q_{24}\)&31&34,4\\
\(y_2\)&18&16,4,3&\(q_{23}\)&19&7,1\\
\(y_3\)&5&40,12,1&\(c\)&24&32,6\\
\(y_4\)&9&34,8&\(d\)&11&44,6\\\bottomrule
\end{tabular}
\end{table}

These are normal subgroups. To check closure, for basis elements
\(u,v\) of each row evaluate \(\lambda_i\cdot\beta(u,v)\). The only
nonzero values are the two ordered pairs of the first and third basis
elements of row \(x_1\). On that row \(\rho_i\) is the product of the
first and third basis coefficients, giving precisely this polarization.
For normality, the form
\(\lambda_i\cdot(\beta(u,v)+\beta(v,u))\) vanishes for each row basis
element \(u\) against all six standard vectors \(v\). These checks extend
by bilinearity. The joint intersection is trivial. Take \(C_*\) to be
the image of the simultaneous quotient map by the \(N_i\).

\begin{lemma}\label{lem:intersection}
Write \(\mu(S)=\dim\bigcap_{i\in S}U_i\) and
\(r(S)=\dim\langle\lambda_i:i\in S\rangle\). Then
\[
 f(S)=\log|\pi_S C_*|=6-\mu(S)+r(S)+{\bf1}_{S=T_{42}},
 \qquad T_{42}=\{x_1,y_4,d\}.
\]
\end{lemma}
\begin{proof}
For a fixed \(v\) in the intersection, the central equations have
\(2^{5-r(S)}\) solutions if consistent. All are homogeneous except
possibly at \(v=42,58\) in the row \(x_1\). The vector \(58\) occurs
only there. At \(42\) the containing rows are exactly \(x_1,y_4,d\);
their masks \(2,9,11\) sum to zero, and every pair is independent.
Thus the sole inconsistency occurs for the indicated triple, whose
intersection in \(V\) has precisely the elements \(0,42\). This halves
the kernel size in that case, as claimed.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:sep}]
Let \(h(S)=f(S)+f(S^c)-11\). Lemma~\ref{lem:intersection} gives the
same five entries \((5,7,7,7,9)\) on
\((V,P_V,VP_V,VQ_V,VP_VQ_V)\) for each of the seven rows of
\eqref{eq:direct}, so every conditional mutual information vanishes.
The four positive conditional entropies are zero. The negative term
uses \(h(dy_4)=7,\ h(x_1dy_4)=8\). Finally \(h(B_0a)=h(B_0)\).
These evaluations require only intersections and ranks of the masks
in Table~\ref{tab:group}. Hence \(\mathcal B(h)=-1\).
By Lemmas~\ref{lem:stab} and~\ref{lem:balanced}, composing \(\mathcal B\)
with unit two-cluster evaluations separates \(\cG_d(h)\) from the
closed stabilizer cone. Here closure is taken for pointwise convergence.

For \(t\) copies the violation is \(t\), so some cut has
\(|t h(S)-s_\phi(S)|\ge t/44\). Both states have flat nonzero Schmidt
spectra, by the rectangular block description and the stabilizer
projector formula. If their ranks are \(r\le R\), project onto the
smaller reduced support on one side of the cut. The larger state's
reduced density has operator norm \(1/R\), so Cauchy--Schwarz bounds
the squared overlap by \(r/R\le2^{-t/44}\). Local isometries preserve
these spectra.
\end{proof}

\section{Matching every strict coarsening}\label{sec:match}

\begin{proof}[Proof of Theorem~\ref{thm:cover}]
For a nonzero vector \(v\) let \(T_v=\{i:v\in U_i\}\).
Expanding the spans in Table~\ref{tab:group} shows that every vector
appearing at least twice appears exactly three times. The set of these
vectors is
\[
 \cR=\{1,2,4,6,7,8,13,16,19,30,32,34,36,38,40,42,44,48\}.
\]
For each such triple the three masks sum to zero. In any row the
vectors of \(\cR\cap U_i\) span \(U_i\) and have just one nontrivial
relation, their sum. For the two-dimensional rows they are all three
nonzero vectors. In the three-dimensional rows they are four distinct
nonzero vectors summing to zero.

Replace the group law by addition and the right sides of the central
equations by linear functionals \(l_i:U_i\to\F_2\). With all \(l_i=0\)
one obtains the projection function \(f_0=6-\mu+r\), differing from
\(f\) only at \(T_{42}\). For any \(w\in\cR\setminus\{42\}\), join \(42\)
to \(w\) in the graph on \(\cR\) where two vertices share an edge if
they occur together in some row. The graph is connected: row \(c\)
joins \(6,32,38\), the five \(q\)-rows and \(d\) reach all remaining
vertices except \(13,19,30\), and these are reached via \(x_3,x_2,x_1\).

For each edge of a simple path choose a witnessing row. Add to its
functional the linear form whose values on the repeated vectors are
one at the two endpoints of that edge and zero elsewhere. This is
possible by the unique relation in that row. The parity
\(\sum_{i\in T_v}l_i(v)\) is then one precisely at \(42,w\). The same
consistency count as in Lemma~\ref{lem:intersection} gives projection
function \(f_0+{\bf1}_{S=T_{42}}+{\bf1}_{S=T_w}\). Thus for each \(w\),
including the unmodified choice at \(42\), a binary linear code disagrees
with \(f\) only at \(T_w\). Its normalized uniform superposition is a CSS
state, stabilized by translations in the code and phases in its dual.

It suffices to keep \(w\in\{1,2,6,16,30,32,34,38\}\). The membership
sets in these eight triples, in the label order of Section~\ref{sec:balance},
are
\[
\begin{gathered}
 \{16,30\},\{1,34\},\{2\},\varnothing,\{2,30\},\{16\},\{1\},\{34\},\\
 \{30\},\{16,32\},\{32\},\{2,38\},\{34,38\},\{1,6\},\{6,32,38\},\{6\}.
\end{gathered}
\]
They are distinct. A pair in one merged block therefore has exactly one
member in some \(T_w\). Neither this triple nor its complement can be
a union of blocks. All accessible cuts match, and Theorem~\ref{thm:price}
gives equality simultaneously at all placements of the merged parties.
\end{proof}

Within this family, \(k\) chosen triples need sixteen distinct incidence
vectors. At most one has weight zero and at most \(k\) have weight one,
so \(3k\ge 2(16-1)-k\), forcing \(k\ge8\). The optimal number among
arbitrary stabilizer realizations remains open, as do the minimum
number of parties needed for separation and the best overlap exponent.
\section*{Use of generative AI}
\phantomsection\addcontentsline{toc}{section}{Use of generative AI}
ZiBo Diao organized the automated investigation. OpenAI Codex developed the
mathematical arguments, wrote the verification programs and prepared the
manuscript. Gemini and Claude critiqued the mathematical draft. Codex
evaluated their comments and revised the arguments. The computational
checks cover the stated finite cases. The proofs and references await
independent human verification.
\phantomsection
\end{document}